\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor,hyperref,microtype}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black}
\definecolor{ink}{HTML}{17344B}
\definecolor{muted}{HTML}{486070}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\odd}{\operatorname{odd}}
\newcommand{\cost}{\operatorname{fdim}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\bits}{\{0,1\}}
\title{\color{ink}\bfseries Exact quantum memory with a hidden loading set\\[2pt]\large The maximum-matching law}
\author{John Tripodo}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A memory is loaded with bits at a permitted subset of sites, receives an independent command that can flip each site, and subsequently answers a single chosen question. The loaded subset is hidden in the average memory state; queried loaded bits must be returned exactly, and unloaded bits give fair answers. For an arbitrary covering family of permitted subsets, form the graph \(G\) connecting sites that are never loaded together. The classical privacy converse gives an optimal memory of \(2^d\) states; our quantum theorem gives exactly \(2^{d-\nu(G)}\) dimensions, where \(d\) is the number of sites and \(\nu(G)\) the maximum matching number. The converse allows arbitrary finite-dimensional preparations, channels with discarded environments, and binary measurements, not merely Pauli encodings. Exact readout forces independent sign symmetries of a finite-dimensional operator algebra; a block-orbit argument and the Tutte--Berge formula then force the matching bound. A qubit for each matched pair achieves it. In particular, permitting every pair of sites, even if no trial ever loads more than two, removes the exact quantum advantage.
\end{abstract}
\noindent\textbf{Main result.} For the precise finite memory experiment specified in Section~\ref{def:model}, the minimum persistent classical and quantum dimensions are
\[
 \boxed{D_{\rm cl}=2^d,\qquad D_{\rm q}=2^{d-\nu(G)}.}
\]
The result concerns exact label hiding and deterministic loaded readout, not approximate or asymptotic coding. It even lower-bounds the post-command carrier when the input carrier is arbitrarily larger. All logarithms below are base two.

\section{Why a matching?}
Imagine one hundred switches. Some are loaded, then an independent command may flip any of them. Only one switch will be asked about. The memory must not reveal which subset was loaded, when averaged over its fair bits. A qubit can encode either of two signs along distinct Pauli axes. This saves a dimension only when the two signs never have to be loaded together. The surprising part is the converse: no more elaborate encoding, collective measurement, or irreversible command can improve on making as many disjoint pairs as possible.

\begin{center}
\small
\begin{tabular}{@{}p{0.62\linewidth}rr@{}}
\toprule
Loading rule on 100 sites & Classical bits & Qubits\\
\midrule
Only one site per trial & 100 & 50\\
Maximum matching of size 40 & 100 & 60\\
Maximum matching of size 10 & 100 & 90\\
Every pair occurs in some permitted set & 100 & 100\\
\bottomrule
\end{tabular}
\end{center}
The last row is not a bound on storing all one hundred independent bits in one trial: even when every permitted set has size two, the mask and the hiding requirement force the same dimension. The theorem deals with a specific operational task. It does not assert a limit on the information capacity of a general quantum memory, nor does it contradict the Holevo bound.

\section{The operational experiment}
\label{def:model}
Let \(V=\{1,\ldots,d\}\), and let \(\F\subseteq 2^V\) be a nonempty family satisfying \(\bigcup_{S\in\F}S=V\). A trial consists of three calls.
\begin{enumerate}
\item \textbf{Load.} Given \(S\in\F\) and a bit vector \(b\in\bits^V\), prepare a density operator \(\rho_{S,b}\) depending only on \(b|_S\).
\item \textbf{Mask.} Given \(g\in\bits^V\), apply a channel \(\Phi_g\) from a fixed finite-dimensional input space to a fixed finite-dimensional output space. No extra copy of the loaded subset, bits or earlier controls is available.
\item \textbf{Read.} Given one site \(i\), perform a binary measurement described by a Hermitian contraction \(F_i\) on the output space, fixed independently of \(S,b,g\). Its signed expectation must obey
\[
\Tr[F_i\Phi_g(\rho_{S,b})]=
\begin{cases}
(-1)^{b_i+g_i},&i\in S,\\
0,&i\notin S.
\end{cases} \tag{1}
\]
\end{enumerate}
Write 
\[
 \sigma_S=2^{-d}\sum_{b\in\bits^V}\rho_{S,b}.
\]
The \emph{average-set hiding} condition is that \(\sigma_S=\sigma\) is independent of \(S\). This is equality of density operators, not equality of the outcomes of some selected measurement. It conceals \(S\) from the memory alone for independently uniform loaded bits. It does not require secrecy against an arbitrary purification or external side information. Masks and queries are arbitrary independent commands; the rules hold for every \(g,i\), not only in expectation over the choice of command. A measurement need only be binary, not projective. Environments may be discarded during any channel, but any system retained for later use must be counted as part of the carrier.

The classical analogue uses probability vectors \(p_{S,b}\), stochastic maps \(T_g(y|z)\), and real readings \(f_i(y)\in[-1,1]\), with the same expectations and equality of average probability vectors. Both models admit fresh private randomness; an outside record or free shared memory persisting across calls is excluded. The memory cost is the minimum number of levels in a common cap at both interfaces. The lower bounds below in fact apply to the output dimension alone, even if the input has no specified cap.

The never-together graph is
\[
 ij\in E(G)\quad\Longleftrightarrow\quad i\ne j\ \text{and}\
 \nexists S\in\F:\{i,j\}\subseteq S.
\]
Thus \(G\) is the complement of the co-loading graph. Neither closure under subsets nor any probability distribution on \(\F\) is required.

\begin{theorem}[Exact matching law]\label{thm:main}
In the model above every classical machine has output dimension at least \(2^d\). Every quantum machine has output dimension at least \(2^{d-\nu(G)}\). Both bounds are attained with input and output dimensions equal to the stated number. Consequently the optimal logarithmic costs are \(d\) bits and \(d-\nu(G)\) qubits, respectively.
\end{theorem}
If \(d=0\) the unique empty loading family consists of the empty set and both costs are zero. Henceforth the proofs also apply with the usual empty-product convention.

\section{Classical benchmark: the privacy converse}
The classical lower bound is an instance of the established single-server information-theoretic private-information-retrieval argument: a request whose classical representation conceals the desired address must allow the receiver to distinguish every possible database \cite{chor,aharonov}. Here the command mask plays the role of the independently selected database, and a fixed positive-probability loading label plays the role of a private request. We reproduce the short support argument in this model for completeness, not as a claim of a new classical privacy lower bound.

Choose any incoming state label \(z\) with positive probability in the common average. For each \(i\) choose a permitted \(S_i\ni i\) and an assignment \(b^{(i)}\) with \(p_{S_i,b^{(i)}}(z)>0\). Such an assignment exists since the average at \(z\) is positive for every permitted set. For any mask \(g\), the corresponding expected readout equals the extreme value \((-1)^{b^{(i)}_i+g_i}\). It is a convex combination of numbers in \([-1,1]\), so every label \(y\) with \(T_g(y|z)>0\) has this reading. In particular its vector of readings on all \(d\) sites is forced to be
\[
 \bigl((-1)^{b^{(i)}_i+g_i}\bigr)_{i=1}^d .
\]
Different masks force different vectors. Each mask has a nonempty output support, and these \(2^d\) supports are disjoint. Hence at least \(2^d\) labels exist. For equality, store all \(d\) bits, using independent fresh fair bits at unloaded sites; the resulting average is uniform for every \(S\). XOR with \(g\), and read the selected stored bit. This proves the classical assertion.

\section{Quantum converse: the algebra that survives an arbitrary channel}
The proof first establishes sign symmetry \emph{without assuming} that the masks are unitary, and subsequently uses the graph to extract the dimension cost.

\subsection{Pulling sharp readings back through the mask}
Let \(K=\supp\sigma\). Every loaded state has support in \(K\), and for each fixed \(S\) the supports of \(\rho_{S,b}\) span \(K\). Compress all pullbacks to \(K\) and set
\[
 A_i=P_K\Phi_0^*(F_i)|_K.
\]
A Hermitian contraction \(A\) with \(\Tr(A\rho)=\pm1\) acts as \(\pm I\) on the support of \(\rho\): positivity of \(I\mp A\) gives this directly. Exact readout for any \(S\ni i\) now implies \(A_i^2=I_K\), because the relevant supports span \(K\). If \(i,j\) are co-loaded, their two actions are scalar on each support of the same ensemble; their commutator therefore vanishes on a spanning collection. Thus
\[
 A_i=A_i^\dagger,\quad A_i^2=I_K,\quad
 [A_i,A_j]=0\quad (i\ne j,\ ij\notin E(G)).
 \tag{2}
\]
The same support argument for every \(g\) gives
\[
 P_K\Phi_g^*(F_i)|_K=(-1)^{g_i}A_i. \tag{3}
\]
Importantly, no anticommutation on edges of \(G\) has been asserted.

\begin{lemma}[Multiplicative dilation]\label{lem:dilation}
Put \(\A=\operatorname{alg}^*(I,F_1,\ldots,F_d)\subseteq M_D(\C)\), where \(D\) is the output dimension. There is a surjective unital star homomorphism from \(\A\) onto
\[
 \B=\operatorname{alg}^*(I,R_1,\ldots,R_d)
 \subseteq\bigoplus_{g\in\bits^V}\mathcal L(K),\qquad
 R_i(g)=(-1)^{g_i}A_i .
\]
The group \(\bits^V\), with addition modulo two, acts on \(\B\) by independent sign changes of the \(R_i\).
\end{lemma}
\begin{proof}
Choose a Stinespring isometry \(J_g:K\to\C^D\otimes E_g\) for the channel on \(K\). Equation (3) says \(J_g^\dagger(F_i\otimes I)J_g=(-1)^{g_i}A_i\). For every \(v\in K\), the projection of \((F_i\otimes I)J_gv\) onto the range of \(J_g\) has norm \(\|v\|\), whereas the full vector has norm at most \(\|v\|\). The orthogonal remainder vanishes, so
\[
 (F_i\otimes I)J_g=J_g(-1)^{g_i}A_i.
\]
Iterating gives this intertwining for every word, and linearity for every polynomial in the Hermitian generators. If two polynomials agree as operators in \(\A\), their images agree at every \(g\), since \(J_g\) is injective. This proves the unital multiplicative star map and its surjectivity. Translation of the direct-sum index \(g\) by \(h\) multiplies \(R_i\) by \((-1)^{h_i}\), preserving the generated algebra, and defines the stated action.
\end{proof}

\subsection{What a sign-symmetric algebra costs}
A finite-dimensional complex unital star algebra is a direct sum of full matrix algebras. For \(\mathcal D\cong\bigoplus_\lambda M_{a_\lambda}(\C)\), write
\[
 \cost(\mathcal D)=\sum_\lambda a_\lambda .
\]
This is the least dimension of a faithful unital representation: every simple block must be present, and one copy of each suffices. Quotients remove blocks; passing to a unital subalgebra cannot increase this cost, since a faithful representation restricts faithfully. In particular \(D\ge\cost(\B)\).

\begin{lemma}[Independent signs force block-orbit width]\label{lem:orbit}
Let a nonzero finite-dimensional unital star algebra be generated by \(m\) Hermitian unitaries, with the independent sign-flip action of \(\bits^m\). Every orbit of simple matrix blocks has sum of block sizes at least \(2^{\lceil m/2\rceil}\).
\end{lemma}
\begin{proof}
A block orbit has \(2^r\) blocks, each of size \(a\), with stabilizer \(H\) of dimension \(m-r\) over \(\mathbb F_2\). Every character of \(H\) extends to the full sign group. For each such extension, multiply the generators in a fixed order using exactly the subset corresponding to the character. The resulting unitary is a character eigenvector for the sign action. Its projection to the selected block is still unitary, and is an eigenvector for the chosen character of \(H\).

The matrix block decomposes into the character eigenspaces for \(H\) (finite Fourier projection). Left multiplication by the unitary for any character gives an invertible map between the corresponding translated eigenspaces. Thus all \(2^{m-r}\) character spaces have equal dimension and \(2^{m-r}\) divides \(a^2\). Integer valuations give \(a\ge 2^{\lceil(m-r)/2\rceil}\). The entire orbit costs \(2^ra\ge 2^{\lceil m/2\rceil}\), as claimed.
\end{proof}

\subsection{The sign-symmetric graph algebra theorem}
The following consequence of Lemma~\ref{lem:orbit} is independent of the memory experiment and is the mathematical core of the converse.
\begin{theorem}[Faithful dimension of sign-symmetric graph algebras]\label{thm:graph}
Let \(G\) be a finite simple graph on \(d\) vertices. Let a nonzero finite-dimensional complex unital star algebra \(\B\) be generated by Hermitian unitaries \(R_i\), with \([R_i,R_j]=0\) on the distinct nonedges of \(G\). Suppose each independent choice of generator signs extends to a star automorphism of \(\B\). Then
\[
        \cost(\B)\ \ge\ 2^{d-\nu(G)} .
\]
The bound is attainable for every graph; no anticommutation relation on an edge is required.
\end{theorem}
\begin{proof}
Let \(D=\cost(\B)\) and let \(W\subseteq V\) be arbitrary. For each component \(C\) of the induced graph \(G-W\), let \(\B_C\) be the subalgebra generated by the \(R_i\) for \(i\in C\). Generators in distinct components commute by (2). Multiplication defines a surjective unital star homomorphism
\[
 \bigotimes_C\B_C\longrightarrow
 \operatorname{alg}^*(I,R_i:i\notin W)\subseteq\B.
\]
The tensor product has simple blocks indexed by tuples of factor blocks; their sizes multiply. The map is equivariant for the independent sign actions on different components. Since its quotient is nonzero, some tuple survives; equivariance guarantees that its \emph{whole orbit} survives. This orbit is the Cartesian product of the individual factor orbits. Lemma~\ref{lem:orbit} therefore gives
\[
 D\ \ge\ \prod_C 2^{\lceil |C|/2\rceil}
       =2^{(d-|W|+\odd(G-W))/2}.
 \tag{4}
\]
For \(W=V\) the tensor product is the scalar algebra and the bound is \(1\). Here \(\odd\) denotes the number of odd-order connected components, isolated vertices included.

The Tutte--Berge matching formula \cite{tutte,berge} states
\[
 2\nu(G)=\min_{W\subseteq V}\bigl(d+|W|-\odd(G-W)\bigr).
\]
Maximizing (4) gives exactly \(\cost(\B)\ge 2^{d-\nu(G)}\). Equality is realized by assigning the two Pauli matrices \(X,Z\) to each edge of a maximum matching and \(Z\) to each unmatched singleton, on distinct qubits. Their signs change independently by blockwise Pauli conjugations, and they commute on every nonedge. The full representation has dimension \(2^{d-\nu(G)}\).
\end{proof}
By Lemma~\ref{lem:dilation}, the output algebra of an arbitrary machine surjects onto an algebra satisfying Theorem~\ref{thm:graph}; therefore its output dimension obeys the same lower bound. This argument permits arbitrary matrix blocks and arbitrary relations on the never-together edges. In particular, it does not presuppose a decomposition into pairs. Instead the odd-component obstruction gives the full converse.

\section{Quantum realization}
Take a maximum matching of \(G\). Allocate one qubit to each matched pair and one to each unmatched vertex. Give the first site of a pair observable \(X\) and the second \(Z\); an unmatched site uses \(Z\).
Since no allowed set contains both endpoints of a matched edge, load a pair block in the \(+1\) or \(-1\) eigenstate of its loaded observable, according to the loaded bit. If neither is loaded, use \(I/2\). On an unmatched block use its \(Z\) eigenstate or \(I/2\) accordingly. The product of these preparations depends only on the loaded bits. Each occupied block averages to \(I/2\), independently across blocks. Thus \(\sigma=I/D\) for every allowed \(S\).

For a paired block \(i,j\) with observables \(X,Z\), apply \(Z^{g_i} X^{g_j}\); conjugation changes the indicated signs independently. On an unmatched \(Z\) block use \(X^{g_i}\). The exact readout of a loaded site follows. A measurement on an unloaded site is fair even when the other member of its block is loaded, since the \(X\) and \(Z\) eigenstates are mutually unbiased. All other unloaded blocks are maximally mixed. This meets every condition in (1) with \(d-\nu(G)\) qubits and a unitary channel for each mask. Theorem~\ref{thm:main} follows.

\section{Consequences and limits}
Any simple graph can occur: allow every singleton and every pair that is not an edge. Thus the law is not restricted to a special class of graphs. The arrangement of permitted sets beyond pair co-occurrence cannot change the optimum. Conversely the exact dimension is sensitive to changes in the family of permitted sets, regardless of how small their positive probabilities are.

An instructive obstruction is \(G\) consisting of two disjoint triangles. Every single triangle requires two qubits by Lemma~\ref{lem:orbit}; the cross-triangle observables commute. Equation (4) forces four qubits. Merely counting the six independent sign directions would give only three. The matching construction attains four. This is a small example where the graph's odd components, rather than global sign counting, decide the answer.

\paragraph{The price of exactness.}
The zero-error law is not uniformly stable as the number of sites grows. A companion written proof shows that for \(d\) even, when every pair can be loaded, a random perfect matching stored in a charged classical flag and a two-to-one qubit random-access code achieve exact set hiding and worst-case loaded error \((1-1/\sqrt2)/(2(d-1))\). The dimension is \((d-1)2^{d/2}\). Thus for \(d=100\), zero error needs 100 qubits, while allowing about \(0.148\%\) error needs only 57 qubits (rounding the log-dimension upward). A general information-theoretic converse matches its half-rate as \(d\) grows for sublinear load sizes at the indicated error scale. For a positive load density \(\kappa\), a further companion converse gives rate at least \((1+\kappa)/2\) at vanishing error. At the same positive load density, rate one is forced when the error is \(o(1/d)\). The general interpolating rate is open. The exact theorem in this paper is unchanged, and these noisy extensions are written proofs rather than part of the formal package.

\paragraph{Relationship to thermal reset costs.}
For a fixed positive distribution on permitted sets and independent uniform loaded bits, the exact task itself implies
\[
 I(S,B_S;M)=\mathbb E|S|+I(S;M).
\]
Indeed distinct bit assignments for fixed \(S\) give orthogonal input supports, as zero-mask perfect readout distinguishes some loaded site. Here \(M\) is the input memory, and \(B_S\) its loaded-bit string. Equality of the average states is equivalent to \(I(S;M)=0\). Thus in a separately specified reversible-limit thermodynamic model where the load-information contribution is charged and saturation of the load floor enforces zero set information, the dimension theorem applies at that floor. A general heat equality additionally requires a physical reset/accounting model; conditional erasure and work cost have their own assumptions \cite{faist}. The present result does not establish a universal heat law, nor a discontinuity for approximate hiding.

\paragraph{What the theorem does not say.}
The exact lower bound depends on independent command masks, absence of free surviving side memory, coverage, exact loaded readout, and exact equality of the averaged states. We do not assert that every one of these assumptions is necessary for every formulation. In particular, dropping independent masks or allowing side memory defines a different operational problem. In particular the converse never uses the unloaded fairness clause, whereas the construction does satisfy it. No stability claim for small error, correlated side information, uncounted reference systems, or approximate hiding is established here.

\section{Relation to earlier work}
The pairing construction uses familiar Pauli algebra and mutually unbiased measurements. The ordinary-memory answer and its proof mechanism are background from classical single-server privacy \cite{chor}; the graph-theoretic optimization itself is classical \cite{tutte,berge}. Symplectic descriptions of Pauli commutation, minimal representation costs and rank-based constructions are well developed \cite{sarkaryoder,gunderman,mcnulty}. In particular the faithful block width of a signed Pauli algebra, unlike the dimension of a single irreducible block, counts central sign sectors as well. Rank/matching phenomena for alternating matrix spaces are established in graph and matrix theory \cite{guterman}. For example, in a fixed Pauli-type algebra with binary alternating commutation matrix of rank $r$, the full signed algebra has $2^{d-r}$ simple blocks of size $2^{r/2}$, and its faithful width is $2^{d-r/2}$. The maximum possible alternating-matrix rank with off-diagonal support in $G$ is $2\nu(G)$: a nonsingular principal minor of even order has a nonzero Pfaffian, hence a perfect matching on that vertex subset; a matching itself supplies an alternating block diagonal matrix of rank twice its size. This shows why the formula is natural within a Pauli-type model. Our converse does not assume exact Pauli commutation or a chosen alternating matrix: only the co-loading commutations follow from the operational constraints. The equivariant block-orbit argument closes that generality.

Random-access codes and quantum private information retrieval offer related dimension and communication lower bounds \cite{nayak,aharonov,song}. Their resource models differ: the present experiment has a persistent carrier, an exact independent mask after loading and average anonymity of the loaded \emph{set}, rather than hiding a query from a database server. Neither the underlying matching theorem nor the Pauli construction is claimed as new. The candidate contribution is Theorem~\ref{thm:graph} and the resulting exact quantum dimension for this operational task over \emph{all} finite quantum machines. Searches of related literature found no identical general statement, but did not constitute exhaustive priority clearance.

\section*{Proof evidence and reproducibility}
This paper gives a complete finite-dimensional mathematical proof. A separately assembled formal development spells out finite density matrices, Kraus maps, bounded readings, set hiding and graph matching. Its exact endpoints are \texttt{Matching.C1}, \texttt{Matching.C2}, and \texttt{Matching.MAIN}; the last combines the quantum universal lower bound and exact construction. The formal proof uses finite polynomial, projection and graph lemmas in place of some of the present block-orbit exposition. The \href{https://github.com/jjtripodo-lgtm/hidden-loading-set-quantum-memory-lean/tree/20fd8bf11c9f3da397e321c27d79be41f66caf3f}{dedicated public Lean repository} contains the exact statements, source, and Comparator configuration at an immutable commit. A full standalone Lake build using the pinned Mathlib cache passed with Lean 4.36.0 and trust zero; all twelve axiom reports list only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Official protected Comparator verification of the twelve configured targets passed on 27 December 2026 at the linked immutable commit. The physical accounting paragraph and the noisy-readout paragraph are written arguments, not formal endpoints. The standalone graph-algebra theorem has the same lower-bound mathematical mechanism as the exact proof, but the formal endpoint is the operational machine theorem. No theorem of the paper depends on the computational examples. The exact proof has passed independent AI written review; no human referee report is asserted.

\paragraph{Research provenance.} The original research, formal proofs and drafting were primarily generated by AI systems under John Tripodo's direction, including independent proof reconstruction and adversarial checks. John Tripodo is the sole human contributor, an independent researcher (ORCID 0009-0006-9180-4953). No portion is claimed personally checked and understood by a human. This manuscript is licensed CC BY 4.0; the separate Lean source is Apache-2.0.

\end{document}